\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext,amsmath,amsthm,newpxmath,microtype}
\usepackage[margin=24mm,top=19mm,bottom=19mm]{geometry}
\usepackage[hidelinks,pdftitle={A one-page proof of non-amenability of Thompson's group F}]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N_0}
\begin{document}
\begin{center}
{\Large\bfseries A one-page proof of non-amenability of Thompson's group $F$}\\[5pt]
{\small Based on Mikael de la Salle's
\emph{Thompson's group \(F\) and extensive amenability}~\cite{dlS}}\\[5pt]
{\small Obtained by L. Bartholdi by prompting ChatGPT Astra and Claude Opus, 26.12.2026}
\end{center}

\smallskip
\noindent
Let \(F\) be the group of increasing piecewise linear homeomorphisms of \([0,1]\)
with dyadic breakpoints and slopes in \(2^{\mathbb Z}\), acting on
\(D=\mathbb Z[1/2]\cap(0,1)\).

\smallskip
\noindent\textbf{Theorem.}
\emph{The action of \(F\) on \(D\) is not extensively amenable.
In particular, \(F\) is non-amenable.}

\smallskip
\noindent\textbf{Lemma.}
\emph{On the convex set \(\Delta\subset\ell^2(\N)\) of probability distributions,
there is a map \(f\colon\Delta\to\Delta\) with}
\[
 \|f(p)-p\|>0.05\quad\text{and}\quad\|f(p)-f(q)\|^2\le40\,\|p-q\|
 \quad\text{for all }p,q\in\Delta.
\]

\begin{proof}
Write \(\|p\|_{\ge n}=\bigl(\sum_{k\ge n}p(k)^2\bigr)^{1/2}\) and
\(t_n(p)=\|p\|_{\ge n}+\|p\|_{\ge n+2}\), which decreases to \(0\) in \(n\).
Let \(f(p)\) be the law of \(\min\{n\in\N:t_n(p)\le s\}\), for \(s\) uniformly
distributed in \([0.3,0.5]\).

The mass of \(f(p)\) beyond \(n\) is the probability that \(s<t_n(p)\), so it is a
\(10\)-Lipschitz function of \(p\), since \(t_n\) is \(2\)-Lipschitz. The coordinates
of \(f(p)-f(q)\) are therefore bounded by \(20\|p-q\|\); their absolute values have
sum at most \(2\), and the second claim follows.

Assume for contradiction \(\|f(p)-p\|\le0.05\), and let \(a\le b\) be the extremes of
the support of \(f(p)\). Then \(t_a(p)\le0.5\), so
\(\|p\|_{\ge a}\le0.5\) and \(\|p\|_{\ge a+2}\le0.25\); and \(\|p\|_{\ge b+1}\le0.05\).
If \(b\ge a+3\), then \(t_{b-1}(p)\le0.25+0.05=0.3\), contradicting the choice of \(b\). Hence \(f(p)\) is supported on \(\{a,a+1,a+2\}\), and by
Cauchy--Schwarz \(1/\sqrt3\le\|f(p)\|\le\|p\|_{\ge a}+0.05\le0.55\), a contradiction.
\end{proof}

\begin{proof}[Proof of the theorem]
The second claim follows from the first, since every action of an amenable group
is extensively amenable~\cite[Lemma~2.1]{JMMS}. Suppose for contradiction that the
action is extensively amenable: there is an \(F\)-invariant mean \(\E_Q\) on the
finite subsets \(Q\subset D\), such that every finite \(A\subset D\) is contained in
\(Q\) with probability one.

\medskip
\noindent\textbf{The recursion.}
Fix an integer \(m\ge2\), and choose \(m\) disjoint dyadic subintervals of \([0,1]\).
The \emph{children} \(I_1,\ldots,I_m\) of a dyadic interval
\(I=[k2^{-n},(k+1)2^{-n}]\subset(0,1)\) are their images under the increasing affine
map \([0,1]\to I\). Given \(Q\), we define \(p_I,x(I)\in\Delta\) recursively by
\[
 p_I=\frac1m\sum_jx(I_j),\qquad
 x(I)=\begin{cases}
 \text{the point mass at }0&\text{if a child of \(I\) misses \(Q\)},\\
 f(p_I)&\text{otherwise}.
 \end{cases}
\]
This recursion is valid, since in the second case every child contains fewer points
of \(Q\) than \(I\).

\medskip
\noindent\textbf{Comparing two generations.}
The expectation \(\alpha=\E_Q\langle x(J),x(K)\rangle\) is the same for all pairs of
disjoint dyadic intervals \(J,K\) in \((0,1)\). Indeed, any such pair can be mapped to
any other by an element \(g\in F\) that is affine on \(J\) and on \(K\). It maps
children to children, so \(x(gJ),x(gK)\) computed from \(gQ\) coincide with
\(x(J),x(K)\) computed from \(Q\); and \(\E_Q\) is \(F\)-invariant.

Fix \(I\), and write \(p=p_I\) and \(p_i=p_{I_i}\). Then \(\|p\|^2\), \(\|p_i\|^2\) and
\(\langle p,p_i\rangle\) are averages of \(m^2\) scalar products
\(\langle x(J),x(K)\rangle\in[0,1]\). The intervals \(J,K\) are disjoint, except for
\(m\) pairs with \(J=K\) in each of the first two averages and \(m\) pairs with
\(J=I_i\) in the third. Hence
\[
 \E_Q\|p-p_i\|^2\le2\bigl(1/m+(1-1/m)\alpha\bigr)-2(1-1/m)\alpha=2/m.
\]

\medskip
\noindent\textbf{The contradiction.}
With probability one, \(Q\) meets every grandchild of \(I\), so \(x(I_i)=f(p_i)\) for
every \(i\), and \(p=\frac1m\sum_if(p_i)\). By convexity, the lemma
and Cauchy--Schwarz,
\[
 0.05^2\le\E_Q\|f(p)-p\|^2\le\frac1m\sum_i\E_Q\|f(p)-f(p_i)\|^2
 \le\frac{40}m\sum_i\E_Q\|p-p_i\|\le40\sqrt{2/m},
\]
which is false for \(m\) large enough.
\end{proof}

{\small
\renewcommand\section[2]{\medskip\noindent\textbf{References}\par}
}
\end{document}